\documentclass[11pt,a4paper,twoside]{article}
\usepackage[hmargin=26mm,top=24mm,bottom=21mm,headheight=15pt,headsep=15pt,footskip=11mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,tikz}
\usepackage{microtype,fancyhdr,titlesec}
\usepackage[font=small,labelfont=sc,skip=6pt,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Xiaoyu Li},pdftitle={Entropy Rigidity at the Silver Rate of Gradient Descent},
 pdfsubject={A Perspective from Arithmetic Tensor Geometry},bookmarksnumbered=true}
\titleformat{\section}[block]{\centering\normalfont\large\bfseries}{\thesection.}{.5em}{}
\titlespacing*{\section}{0pt}{16pt plus 3pt minus 3pt}{9pt plus 1pt minus 2pt}
\titleformat{\subsection}[runin]{\normalfont\bfseries}{\thesubsection.}{.45em}{}[.]
\titlespacing*{\subsection}{0pt}{11pt plus 3pt minus 2pt}{.62em}
\AtBeginDocument{%
 \setlength{\abovedisplayskip}{9pt plus 2pt minus 4pt}%
 \setlength{\belowdisplayskip}{9pt plus 2pt minus 4pt}%
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathcal E}

\newcommand{\T}{\mathcal T}

\newcommand{\C}{\mathsf C}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\sq}[1]{\lVert #1\rVert^2}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\conv}{conv}

\allowdisplaybreaks[1]

\newcommand{\nc}{\#_{01}}

\newcommand{\lp}{\log_2}

\newcommand{\Dkl}{D_{\mathrm{KL}}}

\newcommand{\para}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\begin{document}
\thispagestyle{plain}
\begingroup
\centering
{\fontsize{17.5}{22}\selectfont\mdseries Entropy Rigidity at the Silver Rate of Gradient Descent\par}
\vspace{5pt}
{\large A Perspective from Arithmetic Tensor Geometry\par}
\vspace{8pt}
{\large Xiaoyu Li\par}
\vspace{2pt}
{\small University of New South Wales\par}
{\small\href{mailto:xiaoyu.li2@unsw.edu.au}{\texttt{xiaoyu.li2@unsw.edu.au}}\par}
\endgroup
\smallskip
\renewenvironment{abstract}{\begin{list}{}{\leftmargin=1.8em\rightmargin=1.8em}\item\relax
\small\noindent\textsc{Abstract.}\enspace}{\end{list}}
\begin{abstract}
For predetermined nonnegative steps, gradient descent on smooth
convex functions has optimal worst-case rate $n^{-p}$, where
$p=\log_2(1+\sqrt2)$. We prove a rigidity statement for every family
attaining this rate. Recursively split a schedule at its largest
step. Under sampling with weights $(h_i-1)_+^{1/p}$, the mean
relative entropy of the split proportions from a fixed law is
$O(1/\ln n)$, and this order is sharp. The law uniquely maximizes
entropy per cell for tiles of lengths $1,1,2$. We identify the
relative entropy with a difference of arithmetic tensor costs
and prove convergence along chains of $o(\ln n)$ successive splits.
\end{abstract}

\section{Introduction}\label{tests}
The Silver schedule of Altschuler and Parrilo~\cite{AP} places its
longest step between two identical shorter schedules. We show that
the convergence rate alone forces an approximate form of this symmetry,
even for schedules chosen separately at every horizon.

Let $f\colon\R^d\to\R$ be convex and $L$-smooth, meaning
$\|\nabla f(x)-\nabla f(y)\|\le L\|x-y\|$ for all $x,y$, with $L>0$.
Let $x_\star$ minimize $f$. For $h=(h_1,\ldots,h_n)\in[0,\infty)^n$
consider
\begin{equation}\label{setup}
 x_i=x_{i-1}-\frac{h_i}{L}\nabla f(x_{i-1}),\qquad
 \E_n(h)=\sup\frac{2(f(x_n)-f(x_\star))}{L\|x_0-x_\star\|^2}.
\end{equation}
The supremum is over all finite dimensions, all such $f,x_\star$,
and all $x_0\ne x_\star$. The schedule $h$ may depend on $n$ and is
fixed before the first evaluation. Replacing $f$ by $f/L$ reduces
the problem to $L=1$.

Unit steps yield $\E_n\le 1/n$. The schedule of~\cite{AP}
improves this to $O(n^{-p})$, the \emph{Silver rate}, where
\[
 \rho=1+\sqrt2,\qquad p=\lp\rho=1.27155\ldots,\qquad \nu=1/p.
\]
The three-step Silver schedule is $(\sqrt2,2,\sqrt2)$. Define the
scale of a block to be one plus the sum of its steps. The scale of
the full list decomposes into the two child scales and the excess
of the central step over one,
\[
   1+(\sqrt2+2+\sqrt2)=\rho+\rho+1,\qquad
   \frac{(\rho,\rho,1)}{\rho^2}=(\rho^{-1},\rho^{-1},\rho^{-2}).
\]
The same proportions recur at every split of a Silver schedule.
For an arbitrary schedule we remove the largest step in each block
and ask how often these proportions persist.

The answer depends on how the splits are counted.
Theorem~\ref{raw} assigns weight $(h_i-1)_+^\nu$ to step $i$.
The total weight is of order $n\ln n$, of which only $O(n)$ can
lie a fixed distance from the Silver proportions. Under uniform
sampling even one third of the splits can remain exceptional in
the limit. Theorem~\ref{window} shows that a typical split and its
first $o(\ln n)$ ancestors obey the same law.

The three proportions also describe the first tile of a long row
chosen uniformly among the tilings by $0,1,01$. The restriction to
a prescribed split law has a cost in bits. We compute it by the
two-site arithmetic comparison of Section~\ref{pre} and bound it by
a weighted sum of logarithmic gains along gradient trajectories.
The passage to trajectories is the main analytic step.

\para{Related work}
Following work of Ma and Chen~\cite{MC} and Jung, Cho and Yun~\cite{JCY},
Ye and Liu~\cite{YL} obtained the exponent $p$ up to a subpolynomial
factor. Jeong and Hong~\cite{JH} proved the matching lower bound up to
an absolute constant, even for signed steps.
For the dependence on dimension and step signs see Bell~\cite{Bell}.
We adapt the scalar comparison and four-gradient construction
of~\cite{JH}, retaining the loss at each split and allowing a
prescribed set of cuts. We give the required proofs for nonnegative steps.

\section{Preliminaries}\label{pre}
Write $a\lesssim_A b$ if $a\le C_A b$ with $C_A$ depending only on
$A$, and $a\asymp_A b$ for both bounds. Unsubscripted constants are absolute.
We use $x_+=\max(x,0)$, $\mathbf1_E$ for indicators and $\#F$ for cardinality.
We write $\|\cdot\|$ for the Euclidean norm, $\|x\|_1=\sum_j|x_j|$,
and $\ln$ and $\lp$ for natural and binary logarithms.

\subsection{The split tree and its measure}
A block is a contiguous sublist of $h$. Its scale is
$W(I)=1+\sum_{i\in I}h_i$. The \emph{split tree} has the whole list
as its root. An empty block is a leaf of scale one. In each nonempty
block remove its largest entry, choosing the leftmost in a tie. The
remaining left and right blocks, in their original order, are its two
children. Thus the tree has $n$ internal vertices, indexed by the
removed steps, and $n+1$ leaves. Depth counts edges from the root.

Write $X_i,Y_i$ for the child scales at $i$, and
$W_i=X_i+Y_i+h_i-1$ for the scale of the block being split. For $h_i>1$ define its \emph{excess}
$e_i$ and \emph{split law} $Q_i$ by
\begin{equation}\label{observed}
 e_i=h_i-1,\qquad Q_i=\frac{(X_i,Y_i,e_i)}{X_i+Y_i+e_i},
 \qquad Q_*=(\rho^{-1},\rho^{-1},\rho^{-2}).
\end{equation}
The three coordinates refer to the left block, the right block and the excess, respectively. For $\mathcal S(h)=\{i:h_i>1\}$ put
\begin{equation}\label{sampling}
 Z(h)=\sum_{i\in\mathcal S(h)}e_i^\nu,\qquad
 \Pr(V=i)=\pi_i=\frac{e_i^\nu}{Z(h)}\quad (Z(h)>0).
\end{equation}
Steps of size at most one contribute to the scales but carry no sampling weight.

\subsection{The Silver schedule}
The schedule of~\cite{AP} and its normalized error are
\begin{equation}\label{silver}
 H_0=(),\qquad H_{k+1}=(H_k,1+\rho^{k-1},H_k),\qquad
 \E_{2^k-1}(H_k)=(2\rho^k-1)^{-1}.
\end{equation}
Here $k\ge0$ and $\E_0=1$. The error formula is proved in
Appendix~\ref{uppersec}. Induction gives $W(H_k)=\rho^k$ and
$h_i=1+\rho^{v_2(i)-1}$ for $1\le i<2^k$, where $v_2(i)$ is the
largest $j$ with $2^j\mid i$. Indeed, the middle position of
$H_{k+1}$ is $2^k$, and translation by $2^k$ preserves $v_2(i)$
for $1\le i<2^k$. Every split has law $Q_*$. At depth $j$ of $H_k$
the $2^j$ separators have excess $\rho^{k-j-2}$. Hence
\begin{equation}\label{levelmass}
     \sum_{\operatorname{depth}(i)=j} e_i^\nu
       =2^j(\rho^{k-j-2})^\nu=2^k/4\qquad(0\le j<k).
\end{equation}
Thus $\nu$ is the unique exponent giving equal weight to every
level for all $k$. Figure~\ref{fig:tree} illustrates the convention.
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1.05cm,y=0.63cm, font=\small]
\foreach \u/\v in {0/1,2/1,4/5,6/5}{\draw[thick] (\u,0)--(\v,1.32);}
\draw[thick] (1,1.32)--(3,2.55)--(5,1.32);
\foreach \u in {0,2,4,6}{\node[draw,circle,fill=white,inner sep=2.4pt] at (\u,0) {$1$};}
\foreach \u in {1,5}{
 \draw[thin,densely dashed] (\u,1.1)--(\u,-.61);
 \node[fill=white,inner sep=2pt] at (\u,1.32) {$\rho$};
 \node at (\u,-.93) {$\sqrt2$};}
\draw[thin,densely dashed] (3,2.35)--(3,-.61);
\node[fill=white,inner sep=2pt] at (3,2.55) {$\rho^2$};
\node at (3,-.93) {$2$};
\node[anchor=west] at (6.55,2.45) {$\rho+\rho+1=\rho^2$};
\node[anchor=west] at (6.55,1.32) {$1+1+1/\rho=\rho$};
\node[anchor=west] at (6.55,0) {empty blocks};
\node[anchor=west] at (6.55,-.93) {steps in time order};
\end{tikzpicture}
\caption{The scales of $H_2$ above the three steps that join the four leaves.}
\label{fig:tree}
\end{figure}

\subsection{Entropy per cell}
For probability vectors on a finite alphabet set
\[
 H(P)=-\sum_a P_a\lp P_a,\qquad
 \Dkl(P\Vert Q)=\sum_a P_a\lp(P_a/Q_a).
\]
Zero terms are omitted. A positive mass at a zero of $Q$ gives
infinite relative entropy. The inequality $\ln x\le x-1$ gives
$\Dkl(P\Vert Q)\ge0$, with equality only at $P=Q$.
Consider a row tiled with a zero, a one, or a domino carrying $01$.
Tile boundaries are part of the record. There are five tilings of
two cells, since $0|1$ and $01$ are distinct. A tile law $P$ has mean
length $\sum_a |a| P_a=1+P_{01}$, where $|a|$ counts the cells in
tile $a$. Write $\nc(u)$ for the number of occurrences of $01$ in
a binary word $u$. These occurrences are disjoint, so $u$ has
$2^{\nc(u)}$ tilings. The equations
\[
 2\cdot 2^{-p}+2^{-2p}=1,\qquad Q_{*,a}=2^{-p|a|}\quad(a=0,1,01)
\]
give the exact loss of entropy per cell,
\begin{equation}\label{entropycode}
 p-\frac{H(P)}{1+P_{01}}=\frac{\Dkl(P\Vert Q_*)}{1+P_{01}}.
\end{equation}
Consequently $Q_*$ is the unique maximizer of entropy per cell.
For $V\sim\pi$ draw a tile $T$ conditionally on $V=i$ with law
$Q_i$. Its marginal law is $\bar Q=\sum_i\pi_iQ_i$. We write
$I(V;T)=\sum_i\pi_i\Dkl(Q_i\Vert\bar Q)$ for the mutual information.

\subsection{The tile law of a split}\label{words}
For two scales $X,Y$ joined by a step $1+b$, $b>0$, put
\begin{equation}\label{split}
 W=X+b+Y,\qquad Q=(X,Y,b)/W,\qquad
 \kappa=\frac{Q_{01}}{Q_0Q_1}=\frac{bW}{XY}.
\end{equation}
Give $0,1,01$ weights $X,Y,\kappa XY$, respectively. Replacing
$0|1$ by $01$ multiplies the weight by $\kappa$. Summing products of
weights over tilings of $m$ cells and conditioning on the first tile gives
\begin{equation}\label{poly}
 L_0=1,\qquad L_1=X+Y,\qquad
 L_m=(X+Y)L_{m-1}+\kappa XYL_{m-2}.
\end{equation}
Since $W^2=(X+Y)W+\kappa XY$, the roots are $W$ and $-b$.
Indeed $L_m=(W^{m+1}-(-b)^{m+1})/(W+b)$ by substitution.
Under the probability measure proportional to weight, the law of
the first tile for $m\ge2$ is
\[
 \frac{(XL_{m-1},\,YL_{m-1},\,\kappa XYL_{m-2})}{L_m}
                \ \longrightarrow\
 (X/W,Y/W,\kappa XY/W^2)=Q .
\]
Thus the law of a split is also the limiting first-tile law.
For $X=Y=\kappa=1$ all tilings have equal weight and $W=\rho$.

\subsection{Arithmetic tensor cost}\label{atgmain}
In the two-site model of~\cite{ATG}, a shared index with $r$ values
costs $\lp r$ at unit distance. Linear maps at the two sites produce
a matrix $UV^{\mathsf T}$ with $r$ columns in each factor.
Sharing a label in a set of size $D$ requires the diagonal tensor
$I_D=\sum_{i=1}^D u_i\otimes u_i$, where the $u_i$ are the coordinate
vectors. Its exact cost is $\lp D$ by rank factorization.

For a sequence of label sets $\mathcal A_m$ of sizes $D=D_m$ we allow
\begin{equation}\label{arithmetic}
 I_D=Z+2^q B+E,\qquad 2^bZ,\ B\ \text{integral},\qquad
 b/q\to0,\qquad \|E\|_F=o(\sqrt D)
\end{equation}
where $b\ge0,q\ge1$ are integers, the norm is Frobenius and limits
are taken as $m\to\infty$. The robust cost $\C(\mathcal A)$ is the
infimum of $\limsup_m m^{-1}\lp\operatorname{rank}Z$ over these
representations. The modular term may be large and the small
Euclidean error may change the residues.
\begin{lemma}[Stability of diagonal rank]\label{wirebound}
Every representation \eqref{arithmetic} has
$\operatorname{rank}Z\ge(1-o(1))D$.
\end{lemma}
\begin{proof}
Put $A=I_D-E$ and $k=\operatorname{rank}A$. On $\ker A$, $E$ acts as
the identity, so $D-k\le\|E\|_F^2=o(D)$. Take a nonzero $k$-minor.
If $r=\operatorname{rank} Z<k$, expand this minor by columns of $Z+2^qB$.
Every nonvanishing term uses at most $r$ columns of $Z$. The
determinant is therefore a nonzero integer multiple of
$2^{q(k-r)-br}$. Hadamard's inequality, or successive orthogonal
projection of the columns, and the arithmetic--geometric mean give
\[
 2^{q(k-r)-br}\le|\det A_{I,J}|
 \le(\|A\|_F/\sqrt k)^k=2^{o(D)} .
\]
Since $q\ge1$ and $b=o(q)$ this implies $k-r=o(D)$.
\end{proof}

\section{Entropy rigidity}\label{results}
\begin{theorem}[Entropy rigidity]\label{raw}
Fix $A>0$. If $\E_n(h)\le An^{-p}$, then
\begin{equation}\label{entropysum}
 \sum_{h_i>1} e_i^\nu\,\Dkl(Q_i\Vert Q_*)\lesssim_A n,\qquad
 Z(h)\asymp_A n\ln n,
\end{equation}
where the second assertion holds for all sufficiently large $n$.
\end{theorem}

Thus a split $V$ sampled with probability $\pi_i=e_i^\nu/Z(h)$ satisfies
\begin{equation}\label{lawlimit}
 \mathbb E\,\Dkl(Q_V\Vert Q_*)\lesssim_A\frac1{\ln n},\qquad
 \Pr\{\|Q_V-Q_*\|_1>\eta\}\lesssim_A\frac1{\eta^2\ln n}.
\end{equation}
Indeed Taylor's formula for $-H$, whose Hessian is
$\diag(1/P_a)/\ln2$, gives $\Dkl(P\Vert Q_*)\ge
\|P-Q_*\|_1^2/(6\ln2)$ by Cauchy--Schwarz. Apply Markov's inequality.
The dependence on the sampling rule is necessary, as shown in
Section~\ref{sharpness}.

\subsection{Successive splits}
Write $V_0=V$ and let $V_{j+1}$ be the parent of $V_j$ in the split
tree. The parent of a step above one is again above one, whenever it
exists. Define
\[
 L_k(V)=\min\left\{1,\sum_{j=0}^{k-1}\Dkl(Q_{V_j}\Vert Q_*)\right\}
\]
and set $L_k=1$ if the path ends before $k$ vertices are visited.

\begin{theorem}[Successive splits]\label{window}
Under the hypotheses of Theorem~\ref{raw}, for $n$ sufficiently large
and every $k\ge1$,
\begin{equation}\label{pathbound}
                    \mathbb E L_k(V)\lesssim_A k/\ln n .
\end{equation}
\end{theorem}

For $k=o(\ln n)$ the whole path therefore exists with probability
tending to one, and the sum of its divergences tends to zero in
probability. This sum equals the relative entropy of
$\bigotimes_{j<k}Q_{V_j}$ from $Q_*^{\otimes k}$, the law of $k$
independent tiles with distribution $Q_*$, by additivity on products. Only the initial vertex is sampled. The ancestral path is then fixed.

\subsection{The arithmetic meaning of the loss}
Expanding the logarithm through the marginal $\bar Q$ gives
\begin{equation}\label{chain}
 \mathbb E\,\Dkl(Q_V\Vert Q_*)=\Dkl(\bar Q\Vert Q_*)+I(V;T),
 \qquad \bar Q=\sum_i\pi_iQ_i.
\end{equation}
The two terms distinguish aggregate bias from variation among
the splits. For example, the two equally likely laws
$Q_*\pm(\epsilon,-\epsilon,0)$ with $0<\epsilon<1/\rho$ have
marginal $Q_*$ and positive mutual information.

For any finite family of laws $Q_i$ with weights $\pi_i$, choose
nonnegative integers $m_{ia}=m\pi_iQ_{i,a}+O(1)$ of total $m$ by
rounding. Put $m_i=\sum_a m_{ia}$, $m_a=\sum_i m_{ia}$ and
$l=m+m_{01}$. The following nested label sets all use the same row.
\begin{align*}
 \mathcal A_m&=\{\text{all tilings of $l$ cells}\},\\
 \mathcal B_m&=\{\text{tilings in $\mathcal A_m$ with $m_a$ tiles of each kind $a$}\},\\
 \mathcal C_m&=\{\text{tilings in $\mathcal B_m$ with counts $m_{ia}$ in group $i$ for every $i$}\}.
\end{align*}
The groups consist of successive runs of $m_i$ \emph{tiles} in a fixed
order of the indices. Their boundaries in cells are thereby determined
in $\mathcal C_m$. Normalize all three costs by the same $m$, even
though an unrestricted tiling may have a different number of tiles.
\begin{proposition}[Arithmetic cost of prescribing the splits]\label{typecost}
With $\bar Q=\sum_i\pi_iQ_i$, the robust costs satisfy
\begin{align}
 \C(\mathcal A)-\C(\mathcal B)&=\Dkl(\bar Q\Vert Q_*),\nonumber\\
 \C(\mathcal B)-\C(\mathcal C)&=I(V;T),\label{typeeq}\\
 \C(\mathcal A)-\C(\mathcal C)&=\sum_i\pi_i\Dkl(Q_i\Vert Q_*).\nonumber
\end{align}
\end{proposition}
\begin{proof}
By Lemma~\ref{wirebound} and the exact representation $Z=I_D$ it
suffices to count labels. From \eqref{poly} with $X=Y=\kappa=1$
and the multinomial formula,
\[
 |\mathcal A_m|\asymp\rho^l,\quad
 |\mathcal B_m|=\frac{m!}{\prod_a m_a!},\quad
 |\mathcal C_m|=\prod_i\frac{m_i!}{\prod_a m_{ia}!}.
\]
Integrating $\ln x$ between consecutive integers yields
$\ln j!=j\ln j-j+O(\ln(j+2))$, with $0\ln0=0$. Taking logarithms
in base two and dividing by $m$ gives, respectively,
\[
        p(1+\bar Q_{01}),\qquad H(\bar Q),\qquad
                       \sum_i\pi_iH(Q_i)
\]
in the limit. Subtraction proves \eqref{typeeq}.
\end{proof}

Thus a uniformly chosen tiling of $l$ cells meets all local
prescriptions with probability $2^{-m\mathbb E\Dkl(Q_V\Vert Q_*)+o(m)}$.
We take the coding limit at fixed $n$. Theorem~\ref{raw} then bounds
the exponent per prescribed tile as $n$ grows.

\subsection{The choice of exponent}
The weighting in Theorem~\ref{raw} also has a local interpretation.
Take a complete tree of depth $d$ with unit leaf scales and define
each parent scale $W$ by $W^2=(X+Y)W+\kappa_vXY$, as in
Section~\ref{words}. Write $M$ for the root scale. At $\kappa\equiv1$
this gives $H_d$. Varying one factor at depth $j$ gives
\[
 \left.\frac{\partial\ln M}{\partial\ln\kappa_v}\right|_{\kappa\equiv1}
 =\frac{2^{-j}}{\rho^2+1}
 =\frac4{\rho^2+1}\left(\frac{e_v}{M}\right)^\nu .
\]
Indeed, implicit differentiation at $v$ gives $1/(\rho^2+1)$.
At each ancestor the two logarithmic derivatives with respect to
the child scales are equal by symmetry and sum to one by homogeneity.
Thus the same weights that give each level equal mass in
\eqref{levelmass} measure the sensitivity of the root scale.
For an arbitrary tree this calculation no longer applies.
The following inequality is the replacement we need.

\section{The cost of a split}\label{idea}
\subsection{Logarithmic amplification}
On the line take $f(0)=0$, $f'(x)=\min(x,\delta)$ and start at $1$.
For $W=1+\sum_{i=1}^nh_i$ all gradients equal $\delta$ if
$0<\delta\le1/W$. Optimizing over this range yields
\begin{equation}\label{flat}
 \E_n(h)\ge\max_{0<\delta\le W^{-1}}
       \{2\delta-(2W-1)\delta^2\}=\frac1{2W-1}.
\end{equation}
For a block tested separately with $\delta=1/W$ at its own scale
$W$, the endpoint is $1/W$. A following step $1+w$, $w>0$, sends
it to $-w/W$. Exposing an internal step $1+b$ replaces one such
factor by two in the product of separate tests. The ratio is
\begin{equation}\label{refine}
                 \frac{(b/X)(w/Y)}{w/W}=\frac{bW}{XY}=\kappa .
\end{equation}
This identifies the domino factor without any assumption on the
schedule. To use many such factors one must realize their effect
along a trajectory of a single convex function.

\subsection{A supporting inequality}
For a symmetric split with $X=Y=1$ and $a=\kappa=e^\ell$, the growth
factor of \eqref{poly} is $w=1+\sqrt{1+e^\ell}$. Its logarithm
$\lp w$ is an arithmetic cost. Giving a binary word $u$ exactly
$\lfloor(1+a)^{\nc(u)}\rfloor$ labels counts all subsets of its
disjoint pairs $01$ with domino weight $a$, up to a factor of two
from rounding. Apply Lemma~\ref{wirebound}.

For $W=X+Y+b$ put
\begin{equation}\label{powergain}
 \sigma=\frac{W^\nu-X^\nu-Y^\nu}{b^\nu},\qquad
 \psi(\ell)=\frac{w^\nu-2}{(w-2)^\nu},\qquad K=\frac{p}{2-\sqrt2}.
\end{equation}
When $X=Y$, the parent scale is $wX$ and $\sigma=\psi(\ell)$.
Two inequalities suffice in the general case,
\[
                      \sigma\le\psi(\ell)\le\ell/K .
\]
Their equality conditions will force the tile law.

\begin{lemma}[Local entropy loss]\label{def}
For all $X,Y,b>0$, with the notation of \eqref{split},
\begin{equation}\label{scalar}
 b^\nu\ell-K(W^\nu-X^\nu-Y^\nu)
        \ \ge\ c b^\nu \Dkl(Q\Vert Q_*).
\end{equation}
The left side vanishes exactly at $Q_*$. Moreover, for
\begin{equation}\label{simpleprice}
 d=\min\{1,\|(X/b,Y/b)-(\rho,\rho)\|\}
\end{equation}
one has $\Dkl(Q\Vert Q_*)\asymp d^2$. On $d\ge\delta>0$ the left
side of \eqref{scalar} dominates $c_\delta b^\nu(1+|\ell|)$.
\end{lemma}
\begin{proof}
\emph{Symmetrization.}
Write $x=X/b,\ y=Y/b$. From $axy=1+x+y$ we obtain
\[
       (ax-1)(ay-1)=1+a,\qquad
       ax=1+e^{t+u},\qquad ay=1+e^{t-u},
       \qquad t=\tfrac12\ln(1+a).
\]
Both factors are positive. With $g(t)=\ln((1+e^t)^\nu-1)$,
\begin{equation}\label{symmetrize}
   1+a^\nu\sigma
   =\big((ax)^\nu-1\big)\big((ay)^\nu-1\big)
   =\exp\{g(t+u)+g(t-u)\}.
\end{equation}
Here $g''<0$. Indeed $g'(t)=\nu(1-v)/(1-v^\nu)$ for
$v=(1+e^t)^{-1}$. The secant slope $(1-v^\nu)/(1-v)$ of the
strictly concave power function has strictly negative derivative in
$v$. Thus \eqref{symmetrize} is maximized at $u=0$, giving
$\sigma\le\psi(\ell)$ with equality only for equal children.

\emph{Tangency.}
We have $\psi(0)=0$ and $\psi'(0)=\nu(2-\sqrt2)=1/K$.
To see that $\psi''<0$, put $\alpha=1-\nu$. Differentiation gives
\begin{align*}
 \psi'(\ell)&=\nu\,\frac{w}{w-1}\,
              \frac{1-w^{-\alpha}}{(w-2)^\nu},\\
 \frac{d\ln\psi'(\ell)}{d\ln w}
    &=-\frac1{w-1}+\frac{\alpha}{w^\alpha-1}
                  -\frac{\nu w}{w-2}<\frac12-\nu<0.
\end{align*}
We used $\alpha/(w^\alpha-1)\le1/\ln w\le 1/(w-1)+1/2$,
the latter inequality following by differentiating
$\ln w-2(w-1)/(w+1)$. The tangent at zero now gives the second
inequality.

\emph{The remainder.}
The two losses add exactly,
\begin{equation}\label{decompose}
 \ell-K\sigma=
 K\{\psi(0)+\psi'(0)\ell-\psi(\ell)\}
      +K\{\psi(\ell)-\sigma\}.
\end{equation}
Near $(\ell,u)=(0,0)$ the first brace dominates $\ell^2$ and
the second dominates $u^2$, by the strict second derivative bounds.
The coordinates $(\ell,u)$ and $(x,y)$ are smoothly invertible
there. Away from this point, the first brace grows at least linearly
at both ends of the $\ell$-axis by strict concavity. For bounded
$\ell$ the second increases strictly with $|u|$ by \eqref{symmetrize}.
These facts give a lower bound by a positive multiple of $d^2$ and
the stated bound on $d\ge\delta$. Finally, $Q=(x,y,1)/(1+x+y)$
has smooth inverse near $Q_*$. Relative entropy is comparable to
squared distance there, and is bounded and strictly positive on
the complement of any neighborhood of $Q_*$ in the closed simplex.
\end{proof}

\para{The equality conditions}
The two losses in \eqref{decompose} have a direct interpretation
in terms of the three probabilities. Symmetry means $Q_0=Q_1$.
Tangency means $a=1$, or $Q_{01}=Q_0Q_1$. Thus a common single-tile
probability $r$ must satisfy $2r+r^2=1$. In particular the lengths
$1,1,2$ arise because a joined pair and two successive singles have
the same weight at equality.

\para{Summation over a forest}
Consider a forest, that is, a finite collection of ordered binary
trees with positive masses at the leaves. Each internal vertex $v$ has
child masses $X_v,Y_v$, separator $b_v>0$ and mass
$m_v=X_v+b_v+Y_v$. Use \eqref{split} at $v$ and put $\tau_v=b_v^\nu$,
$\ell_v=\ln\kappa_v$. Summing \eqref{scalar} gives
\begin{equation}\label{telescope}
 c\sum_v\tau_v\Dkl(Q_v\Vert Q_*)\le
 \sum_v\tau_v\ell_v+
 K\left(\sum_{\rm leaves}m_v^\nu-\sum_{\rm roots}m_v^\nu\right).
\end{equation}
In \eqref{telescope} the unqualified sums run over internal vertices. For $\pi_v=\tau_v/\sum_u\tau_u$, the left side equals
$c(\sum_v\tau_v)(\C(\mathcal A)-\C(\mathcal C))$ by Proposition~\ref{typecost}.
Each mass shared by two successive levels cancels. What remains is to bound
the weighted amplification and the boundary masses.

\section{Proof of the main theorems}\label{shape}

\subsection{Cuts and covers}
For a set $D$ of indices, cutting at $D$ leaves $|D|+1$ blocks
$\mathcal I(D)$, including empty ones. Set
\begin{equation}\label{anycuts}
 B(D)=\sum_{I\in\mathcal I(D)}W(I)^\nu,\qquad V_\nu(h)=\min_D B(D).
\end{equation}
Equivalently $V_\nu(h)$ is the minimum cost of covering the partial
sums $0,h_1,h_1+h_2,\ldots,\sum_i h_i$ by closed intervals $J$ of cost
$(1+|J|)^\nu$. Each block gives its span. Conversely merge overlapping
intervals by subadditivity, trim to the extreme points covered and cut
at each step passing from one interval to the next.

Write $Q_i^D$ for the law at $i\in D$ with $h_i>1$ when only entries
in $D$ are eligible for splitting. All entries still count in the
child scales. For $D=\{1,\ldots,n\}$ one recovers $Q_i$.
\begin{proposition}[Estimate for a prescribed set of cuts]\label{finite}
There is an absolute $t_*>1$ with the following property.
Let $r=\E_n(h)$, $t_*\le t\le(2r)^{-1}$, and suppose
$D\supseteq\{i:h_i\ge t\}$. Then
\begin{equation}\label{finiteineq}
 t^\nu\left(1+\sum_{h_i\ge t}\left(1+\ln\frac{h_i}{t}\right)\right)
 +\sum_{\substack{i\in D\\1<h_i<t}}
     e_i^\nu\Dkl(Q_i^D\Vert Q_*)\ \lesssim\ B(D).
\end{equation}
When $D$ contains all indices we also have
\begin{equation}\label{drop}
         \sum_{t_*<h_i<t}(X_i^\nu+Y_i^\nu-W_i^\nu)_+\lesssim n .
\end{equation}
\end{proposition}
In \eqref{finiteineq} the first term controls the largest steps, while the second controls
the remaining splits. The weights arise by exposing all separators
with $b_v^\nu>x$ in decreasing order and integrating over $x>0$.
A split contributes its gain $\ell_v$ for an interval of length
$b_v^\nu$, as in \eqref{telescope}. A fixed loss per test would
accumulate over $\ln n$ levels by \eqref{levelmass}.
Appendix~\ref{lower} avoids this loss by averaging tests of a vertex
and both children. Appendix~\ref{turns} realizes each test on a
single smooth convex function.

\begin{corollary}[Covering inequality]\label{cover}
There is an absolute constant $c>0$ such that, for every $n\ge1$ and
every $h\in[0,\infty)^n$,
\begin{equation}\label{covereq}
                    \E_n(h)\ \ge\ c\,V_\nu(h)^{-p}.
\end{equation}
\end{corollary}
\begin{proof}
Take $t=(2\E_n(h))^{-1}$ and a minimizing set in \eqref{anycuts}. If
$t<t_*$, then $t^\nu\lesssim1\le B(D)$. If some $h_i\ge t$ is
uncut, its block already contributes at least $t^\nu$. In the
remaining case \eqref{finiteineq} gives the same bound up to an
absolute constant. Raising to the power $p$ proves \eqref{covereq}.
\end{proof}
Since $V_\nu(h)\le n+1$, taking $2^k\le n+1<2^{k+1}$ and appending
zeros to $H_k$ yields with \eqref{silver}
\begin{equation}\label{mainrate}
 c(n+1)^{-p}\ \le\ \inf_{h\in[0,\infty)^n}\E_n(h)\
                     \le\ \rho(n+1)^{-p}.
\end{equation}

\subsection{Total weight and entropy loss}
First take $D=\{1,\ldots,n\}$ in Proposition~\ref{finite}.
Since $B(D)=n+1$, we obtain, with $r=\E_n(h)$,
\begin{equation}\label{count}
       t^\nu\#\{i:h_i\ge t\}\lesssim n
                   \qquad (0<t\le1/(2r)).
\end{equation}
For $t<t_*$ this follows simply from the number of steps.
\begin{proof}[Proof of Theorem~\ref{raw}]
Assume $r\le An^{-p}$ and write $R=1/(2r)\asymp_A n^p$ by
\eqref{mainrate}. For large $n$, take $t=R$ and all cuts in
\eqref{finiteineq}. The divergence sum below $R$ is $O(n)$, and
\[
                 \sum_{h_i\ge R}(1+\ln(h_i/R))\lesssim_A 1 .
\]
There are only $O_A(1)$ larger steps, each of weight $O_A(n)$.
Relative entropy from $Q_*$ is bounded by $2p$, proving the first
assertion. For bounded $n$ apply the error bound to $f(x)=u x^2/2$.
Then $P(u)=\prod_i(1-uh_i)$ is bounded by $\sqrt{2A}$ on $[1/2,1]$,
so interpolation at $n+1$ fixed points bounds $-P'(0)=\sum h_i$.

Each dyadic interval $[t,2t)$ with $1\le t\le R$ contributes $O(n)$
to $Z(h)$ by \eqref{count}, proving the upper bound. For the lower bound,
cut at every step $h_i\ge t$. For $t\ge1$ a remaining block of sum $s$
costs at most $t^\nu(1+s/t)$. Hence
\[
 V_\nu(h)\le t^\nu\left(1+\sum_i\min(1,h_i/t)\right).
\]
By Corollary~\ref{cover} the left side is $\gtrsim_A n$.
Integrate against $dt/t$ from $1$ to $n^p$. Since
\[
 \int_0^\infty t^\nu\min(1,h/t)\frac{dt}{t}
       =\frac{h^\nu}{\nu(1-\nu)},
\]
we get $n\ln n\lesssim_A n+\sum_i h_i^\nu\le 2n+Z(h)$.
This proves the required lower bound for all sufficiently large $n$.
\end{proof}

\subsection{Successive ancestors}
To pass from a split to its parent, use the weights
\[
        s_v=\min\{W_v^\nu,8e_v^\nu\}\qquad (v\in\mathcal S(h)).
\]
They satisfy $e_v^\nu\le s_v\le8e_v^\nu$. The truncation keeps a
single exceptional split from carrying the weight of its entire block.
Write $a(v)$ for the parent and give the root a formal parent
$\partial$.

\begin{lemma}[Transport to the parent]\label{transport}
Under the hypotheses of Theorem~\ref{raw}, for all sufficiently
large $n$ and every $f\colon\mathcal S(h)\cup\{\partial\}\to[0,1]$,
\begin{equation}\label{transporteq}
       \sum_v s_v f(a(v))\le\sum_v s_v f(v)+O_A(n).
\end{equation}
Here both sums are over $\mathcal S(h)$.
\end{lemma}

\begin{proof}
Let $s'_v$ be the sum of the weights of the children in $\mathcal S(h)$.
By ordering, $s'_v\le16e_v^\nu$. Hence the steps with $1<h_v\le t_*$
or $h_v\ge R=(2\E_n(h))^{-1}$ contribute $O_A(n)$ in total, by the
proof of Theorem~\ref{raw}. The root weight is also $O_A(n)$.

For $t_*<h_v<R$ there are two cases. If $s_v=W_v^\nu$, then
$(s'_v-s_v)_+\le(X_v^\nu+Y_v^\nu-W_v^\nu)_+$. Otherwise
$Q_{v,01}<8^{-p}<\rho^{-2}$, so $\Dkl(Q_v\Vert Q_*)$ is bounded
below by a positive constant. Summing and using \eqref{drop} in the
first case and Theorem~\ref{raw} in the second gives
$\sum_v(s'_v-s_v)_+\lesssim_A n$. Grouping by parent proves
\eqref{transporteq}.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{window}]
Set $L_0=0$ everywhere and $L_j(\partial)=1$ for $j\ge1$. Then
$L_j(v)\le\Dkl(Q_v\Vert Q_*)+L_{j-1}(a(v))$ for $j\ge1$.
Multiply by $s_v$ and sum. Theorem~\ref{raw} and \eqref{transporteq}
give
\[
                \sum_v s_v L_j(v)\le O_A(n)+\sum_v s_v L_{j-1}(v).
\]
Iteration and division by $Z(h)\asymp_A n\ln n$ prove \eqref{pathbound}.
\end{proof}
\subsection{Sharpness and the choice of measure}\label{sharpness}
Call a join \emph{balanced} if $\kappa=1$. Its parent scale is
\begin{equation}\label{join}
  W=J(X,Y)=\tfrac12\left(X+Y+\sqrt{(X+Y)^2+4XY}\right).
\end{equation}
Starting with empty lists and iterating balanced joins on an ordered
full binary tree $\T$ gives a schedule $h(\T)$ of scale $W_\T$.
The composition argument of Appendix~\ref{uppersec} gives
\begin{equation}\label{treeerr}
       \E_n(h(\T))=(2W_\T-1)^{-1},\qquad n+1=\#\{\text{leaves of }\T\}.
\end{equation}
See also~\cite{AP,GSW,LCJW}. For lists with all steps above one,
zero total divergence characterizes the Silver schedules. Inductively
both sublists are Silver, equality of scales forces equal depths,
and the third coordinate fixes the joining step.

Join $H_k$ and $H_{k+1}$ by \eqref{join}. The new list has
$n=3\cdot2^k-1$ entries and scale $J(1,\rho)\rho^k$, so its error
is of order $n^{-p}$ by \eqref{treeerr}. The joining step has excess
$\beta\rho^k$, where
\[
           \beta(1+\rho+\beta)=\rho,\qquad \beta>1/\rho.
\]
The inequality follows by substitution of $1/\rho$ on the left.
The joining step is therefore larger than every step of either
sublist. Its law is $Q=(1,\rho,\beta)/(1+\rho+\beta)\ne Q_*$.
Every other split has law $Q_*$. The first sum in \eqref{entropysum}
is exactly $\beta^\nu 2^k\Dkl(Q\Vert Q_*)\asymp n$.
Thus the order $1/\ln n$ in Theorem~\ref{raw} is attained.

The same construction shows why sampling uniformly among the steps
above one fails. Start with the unequal join of $H_0$ and $H_1$, of
scale $M=J(1,\rho)$. Repeatedly join two identical copies at
$\kappa=1$. After $d$ repetitions there are $3\cdot2^d-1$ steps,
all above one, and the scale is $M\rho^d$. Every new joining step
is larger than all the steps it separates, since the first new
excess is $M/\rho>\beta$ and subsequent ones grow by $\rho$.
The $2^d$ original unequal joins retain the same law $Q\ne Q_*$.
At the $j$th repetition the new steps contribute total weight
$2^{d-j}(M\rho^{j-2})^\nu=2^{d-2}M^\nu$ to the final tree.
The probabilities of seeing an unequal join under the two sampling
rules are therefore
\[
   \Pr_{\rm uniform}=\frac{2^d}{3\cdot2^d-1}\longrightarrow\frac13,
   \qquad
   \Pr_{\pi}=\frac{\beta^\nu}{\beta^\nu+1/2+dM^\nu/4}
                  \longrightarrow0 .
\]

Even the length scale in Theorem~\ref{window} is sharp in order.
For $H_d$, equation~\eqref{levelmass} makes the depth uniform on
$\{0,\ldots,d-1\}$. All divergences vanish, so
$\mathbb E L_k=\min(1,(k-1)/d)$ just from paths that end too early.

\para{Further direction}
The proof uses the cost identity for a distribution on splits and a
separate test of the order in which the steps occur. An open problem
is to encode the order by a fixed configuration of sites so that an
arithmetic comparison alone yields the cut estimate \eqref{finiteineq}.

\phantomsection\clearpage
\appendix
\renewcommand{\theHtheorem}{app.\thesection.\arabic{theorem}}
\renewcommand{\theHequation}{app.\thesection.\arabic{equation}}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}
\titleformat{\section}[block]{\centering\normalfont\large\bfseries}{Appendix \thesection.}{.45em}{}
\section{A composition inequality for smooth convex functions}\label{uppersec}

For $1$-smooth $f$, integrate the gradient on the segment from $x$
to $y=x-\nabla f(x)$ to obtain
$f(y)\le f(x)+\ip{\nabla f(x)}{y-x}+\sq{y-x}/2
=f(x)-\sq{\nabla f(x)}/2$.
With convexity this gives
$2(f(y)-f(x_\star))\le\sq{x-x_\star}-\sq{y-x_\star}$.
Summing and using monotonicity proves the unit-step bound in Section~\ref{tests}.

\para{Composition of certificates}
At a point $z$ set $v_z=\nabla f(z)$, $u_z=z-v_z$ and
$F_z=f(z)-\sq{v_z}/2$. The triples satisfy
\[
 B(i,j):=F_i-F_j-\ip{v_j}{u_i-u_j}\ge0.
\]
Indeed, apply the unit-step decrease at $i$ to
$f-\ip{v_j}{\,\cdot\,}$, which is minimized at $j$.

\begin{definition}[A certified transition]
Write $s_0\xrightarrow{W}r$ if, for $g=(s_0-u_r)/W$, the plane of
slope $g$ through $(u_r,F_r)$ lies below all the data after lowering it by
$W(\sq{g}-\sq{v_r})/2$. Equivalently, for every reference point $z$,
\[
 C_W(s_0,r;z):=\sq{s_0-u_z}-\sq{u_r-u_z}-W^2\sq{v_r}
                    -2W(F_r-F_z)\ge0 .
\]
\end{definition}

Expanding the first two squares gives the equivalence. At $z=r$ we see
that the lowering is nonnegative. The empty run is certified at $W=1$
because $C_1(s_0,s_0;z)=2B(z,s_0)$. Even the scale is forced. On
the unit-slope ramp started far to the right, $g=(1+\sum h_i)/W$.
Testing far out on the same ray gives $g\le1$ and testing at $r$ gives
$g\ge1$.

\begin{proposition}[Universal composition]\label{comp}
Fix $X,Y>0$, $b\ge0$, $W=X+b+Y$. The implication
\[
 s_0\xrightarrow{X}m,\qquad u_m-bv_m\xrightarrow{Y}r
 \quad\Longrightarrow\quad s_0\xrightarrow{W}r
\]
holds for every smooth convex $f$ with $L=1$ and all such data
if and only if $bW\le XY$.
\end{proposition}
\begin{proof}
Necessity follows on $f(x)=x^2/2$, taking $s_0=1$, $m=1/X$,
$r=-bm/Y$. Both premises hold with equality. For sufficiency write
$C_L,C_R,C$ for the three expressions, and put
$A=\sq{v_m}$, $V=\sq{v_r}$, $d=u_m-u_r$, $\Delta_f=F_m-F_r$.
With $D=(X-b)A-(W+Y)V+2\Delta_f$, expansion gives
\begin{align*}
 C(z)&=C_L(z)+C_R(z)+2bB(z,m)+(X+b)D,\\
 (Y-b)D&=C_R(m)+C_R(r)+2bB(r,m)+(XY-bW)(A-V).
\end{align*}
At balance this already proves the result. In general $b<Y$, and
$C_R(r),C_R(m)\ge0$ together with $\Delta_f\le\ip{v_m}{d}$ give
\[
 Y^2V\le\min\{\sq{d-bv_m},\ (Y^2+b^2)A-\sq{d-Yv_m}\}.
\]
If $V>A$, then $\|d-bv_m\|>Y\sqrt A$ while
$\|d-Yv_m\|<b\sqrt A$, contradicting the triangle inequality.
Thus $D\ge0$ and the first identity finishes the proof.
\end{proof}

\begin{proposition}[Tree schedules, cf.\ \cite{AP,GSW}]\label{upper}
Give each leaf of an ordered full binary tree $\T$ an empty list of
scale one. At each internal vertex concatenate the two child lists
around the step $1+b$ of the balanced join \eqref{join}. With $n+1$
leaves, root scale $W_\T$ and resulting list $h(\T)$,
\begin{equation}\label{exacttree}
 \E_n(h(\T))=\frac1{2W_\T-1}.
\end{equation}
\end{proposition}
\begin{proof}
The step $1+b$ takes $m$ to $u_m-bv_m$. Thus Proposition~\ref{comp}
certifies the whole run. Write $W=W_\T$ and $f_\star=f(x_\star)$.
Complete the square at the minimizer,
\[
 \sq{s_0-x_\star}-(4W-2)(f(r)-f_\star)
 =C_W(s_0,r;x_\star)+2(W-1)B(x_\star,r)+\sq{r-x_\star-Wv_r}\ge0.
\]
The ramp \eqref{flat} attains equality.
\end{proof}

\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 2pt}
\section{Averaging over cuts in an ordered forest}\label{lower}
We prove Proposition~\ref{finite} by applying \eqref{telescope} to a
forest adapted to the threshold. Throughout this appendix $D$ in
the forest estimates is a scalar sum. We return to sets of cuts
$D$ in the proof of Proposition~\ref{finite}.

\subsection{The gradient estimate}
To state the estimate precisely we make two adjustments to the masses.
A fixed constant $\Delta$ in place of $1$ leaves room for changes of
direction. An additional mass $H$ at the end represents the accuracy
required at the last iterate.

Fix two absolute constants $1<\Delta<\Lambda$, chosen below. Set
$b_i=h_i-\Delta$. For $\Lambda\le H\le1/(2\E_n(h))$, mark every
$i$ with $b_i\ge H$ and call these $k$ marks \emph{caps}.
We may also mark \emph{any subset} of the steps with $\Lambda<b_i<H$.
Call the latter marks interior cuts. Unmarked steps remain in their
original order, however large they are.

An interval $I$ of uncut entries, called a \emph{gap}, has mass
\[
 m(I)=\Delta+\sum_{i\in I}h_i+H\mathbf1_{\{I\text{ reaches the end}\}} .
\]
The last gap, even when empty, carries the additional $H$.
We regard $H$ as a fictitious final step. The caps give $k+1$ root gaps.
In each, cut recursively at the largest interior mark still present,
breaking ties to the left. This gives an ordered forest whose leaves
are the gaps between all marks. The path from the last root to the last leaf is the terminal path. At an internal vertex $v$ let
$b_v$ be the separating length, $X,Y$ the child masses and $m_v=X+b_v+Y$.
Use \eqref{split} with $W=m_v$ and $b=b_v$, write $\ell_v=\ln\kappa_v$ and put
\[
 \tau_v=b_v^\nu,\qquad
 d_v=\min\{1,\|(X/b_v,Y/b_v)-(\rho,\rho)\|\},\qquad
 T=H^\nu,\qquad B=\sum_{\rm leaves}m_v^\nu-T .
\]

For each root let $w$ be the following cap weight $b_i$, or $H$
at the end. Over roots and internal vertices respectively, set
\[
 Z_0=\sum_{\rm roots}\ln(w/m_v),\quad
 \mathcal P=T Z_0+\sum_v\tau_v\ell_v,\quad D=\sum_v\tau_v d_v^2.
\]
\begin{theorem}[Bound for arbitrary interior cuts]\label{forest}
There are absolute choices of $\Delta,\Lambda$ such that for all the
marks above,
\begin{equation}\label{master}
  T\left(1+k+\sum_{\rm caps}\ln\frac{b_i}{H}\right)
 +\sum_{\rm interior}\tau_v\big(d_v^2+|\ell_v|\big)\ \lesssim\ B .
\end{equation}
\end{theorem}

\para{Lower bound for the weighted sum}
Fix $0<\delta<1/4$.
Put $U=T(1+k+\sum_{\rm caps}\ln(b_i/H))$. Apply \eqref{telescope}
with the additional remainder of Lemma~\ref{def} on $d_v\ge\delta$.
Then
\begin{equation}\label{plow}
 \mathcal P+KB\ \ge\ c(U+D)+c_\delta\sum_{d_v\ge\delta}\tau_v|\ell_v| .
\end{equation}
Indeed, $\ln x\le p(x^\nu-1)$ gives
\[
 T Z_0+K\Big(\sum_{\rm roots}m_v^\nu-T\Big)
 \ge T\Big(pk+\sum_{\rm caps}\ln(b_i/H)\Big)
       +(K-p)\Big(\sum_{\rm roots}m_v^\nu-T\Big).
\]
The terminal root has mass at least $H$. If $k=0$, its mass is at least
$2H$ by \eqref{flat} and $\Delta>1$. As $K>p$, these bounds control the additional term $T$.

\subsection{Frontiers and scores}
A \emph{frontier} is obtained by stopping or descending to both children
at each visited gap, starting at all roots. Each stopped gap closes
at the next exposed cut or cap with weight $w=b_i$, or at the fictitious
end with weight $w=H$. Give it score $\ln(w/m)$. The total score is
\begin{equation}\label{score}
 Z=Z_0+\sum_{v\ {\rm split}}\ell_v,\qquad
 Z_0=\sum_{\rm roots}\ln(w/m).
\end{equation}
By \eqref{refine}, splitting a stopped gap at $v$ changes the score
by $\ell_v$. An upper bound requires a single trajectory for each
frontier. The following test incurs a loss only at the ordinary
nonterminal stops.

Call an internal vertex \emph{good} when $d_v<\delta$. A vertex is \emph{active}
if its parent, itself, its two children and its four grandchildren are
all good, and the cut closing its gap is a good interior vertex off
the terminal path. The closing cut is fixed by the interval, independently
of the frontier on which it appears. No root is active.

\begin{lemma}[Simultaneous tests]\label{test}
There are $0<\mu<\lambda<1$, $\gamma>0$ and a sufficiently small
absolute $\delta>0$ with the following property. For every fixed
$\epsilon>0$ choose $\Delta,\Lambda$ sufficiently large. On any frontier,
select any subset $J$ of its active stops. At each $v\in J$ independently
choose $(l_v,q_v)$ within $\gamma$ of $(\lambda,\mu)$.
If $N_o$ counts the other nonterminal stops, then
\begin{equation}\label{testineq}
 Z+\sum_{v\in J}\left[l_v\ell_v+q_v(\ell_{vL}+\ell_{vR})
                  +\gamma|\ell_v|\right]\le\epsilon N_o .
\end{equation}
Here $vL,vR$ denote the children of $v$.
\end{lemma}

See Appendix~\ref{turns} for the proof. We now average this
inequality with an exact coefficient for every split.
\subsection{The distribution of stopping vertices}\label{random}
Integrating the score of the rule $x<\tau_v$ over $0<x<T$ gives $\mathcal P$ by \eqref{score}. Joint tests introduce
additional coefficients at the stopped vertex and its children.
We compensate for these coefficients by modifying the thresholds.

Set $\tau_v=0$ on leaves. Give each root a virtual parent of weight
$T$. All quantities $J$ below are zero on virtual vertices, leaves and
inactive vertices. For parent $p(v)$, abbreviated $u$, set
\begin{equation}\label{match}
 J_v=\frac{\tau_v\mathbf1_{\{v\ {\rm active}\}}}{1+\lambda+2\mu},
 \qquad r_v=\tau_v-\lambda J_v-\mu J_u .
\end{equation}
Set $r=T$ on virtual parents. A leaf has $r_v=0$ since its parent
cannot be active. The intended length of the interval on which we
stop at $v$ is $F_v=r_u-r_v$. Writing $g$ for the grandparent,
\begin{equation}\label{room}
 F_v-J_v=\tau_u-\tau_v-(1-\lambda)J_v-(\lambda-\mu)J_u-\mu J_g.
\end{equation}

If all three $J$'s vanish this is nonnegative by the ordering of cuts.
Whenever a term is present, $u,v$ are good, so
$\tau_u/\tau_v=2+O(\delta)$ by comparing the two expressions for
$m_v$. If $J_g>0$ we also have $\tau_g/\tau_v=4+O(\delta)$.
At the ideal ratios the three deductions in \eqref{room} sum to
$\tau_v$ when all are present, since
\[
 (1-\lambda)+2(\lambda-\mu)+4\mu=1+\lambda+2\mu .
\]
Omitting any term leaves strict slack. Thus, for small $\delta$,
$F_v\ge J_v$ unless all three are present, in which case
$F_v=(1+O(\delta))J_v$. In particular all thresholds are ordered.

Split at $v$ when $x<r_v$. On the stopping interval $[r_v,r_u)$ use a
joint test for length $j_v=J_v$ if a term is missing, and $j_v=F_v$
otherwise. When $j_v>0$ choose
$(l_v,q_v)=(\lambda,\mu)J_v/j_v$, allowed by reducing $\delta$.
On the rest use the ordinary test. The total coefficient of each
$\ell_v$ in \eqref{testineq}, integrated over $x$, is exactly
\[
 \underbrace{r_v}_{\text{exposed}}
 +\underbrace{\lambda J_v}_{\text{tested here}}
 +\underbrace{\mu J_u}_{\text{tested at the parent}}=\tau_v .
\]
All choices can use intervals, so this amounts to a finite weighted sum.
Summing over all actual vertices, leaves included on the right, gives
\begin{equation}\label{pup}
 \mathcal P+c\sum_{\rm active}\tau_v|\ell_v|
 \le\epsilon\sum_v(F_v-j_v).
\end{equation}

\para{Boundary terms}
We claim that
\begin{equation}\label{bd}
 \sum_{v\ {\rm inactive}}(\tau_v+\tau_{p(v)})
 \ \lesssim_\delta\ (k+1)T+D+B ,
\end{equation}
including leaves. This is the only counting estimate needed.

First take roots, leaves and bad internal vertices. Roots cost at most
$2(k+1)T$ and bad vertices have total weight at most $D/\delta^2$.
A bad parent is charged at most twice. A good parent has weight
$O(m_v^\nu)$. For leaves these powers sum to $B+T$. For a bad child
of a good parent, expand its mass through the connected component of
bad vertices down to leaves or the first good vertices. Each good
boundary mass is $O(b_{\rm parent})$ by ordering, and each bad vertex
has at most two such children. Subadditivity bounds the sum by
$O(B+T+D/\delta^2)$ since these components are disjoint.

Next include good vertices with an ineligible closing cut. On any
downward path, successive good vertices have geometrically decreasing
weights, even if separated by bad ones. Indeed a lower good mass is
at most $(\rho+\delta)b$ for an upper good separator $b$, and at least
$(\rho^2-2\delta)b'$ for its own separator $b'$. Thus the terminal path
has good weight $O(T)$. For a fixed closing cut, the vertices it closes
form a rightmost path in its left subtree, or in a root for a cap or
the fictitious end. Their good weights sum to at most a constant times
the weight of the cut, using $T$ for caps and the end. Summing over
bad cuts, the terminal path and root boundaries gives the claim for
these vertices. A good parent has comparable weight and bad parents
were already paid for.

Finally include vertices whose parent, children or grandchildren fail
the goodness requirement. Passing down one edge costs bounded
multiplicity by ordering. Passing up through good vertices costs a
bounded factor by comparability, and the first bad vertex or root is
already counted. This proves \eqref{bd}.

\begin{proof}[Proof of Theorem~\ref{forest}]
Only stops with an inactive vertex among themselves and their two
nearest ancestors have $F_v-j_v>0$. As $F_v\le\tau_{p(v)}$, their total
cost is bounded by a constant times \eqref{bd}, including the virtual
boundary. Fix $\delta$ as in Lemma~\ref{test}, reducing it if necessary for
\eqref{room}, and let $M_\delta$ be a common bound for the implicit
constants in the preceding count and in \eqref{bd}. Increasing it if
necessary, we obtain
\[
 \mathcal P+c\sum_{\rm active}\tau_v|\ell_v|
       \le\epsilon M_\delta\big((1+k)T+D+B\big).
\]
Choose $\epsilon M_\delta<c_0/2$, where $c_0$ is the coefficient
of $U+D$ in \eqref{plow}, and fix $\Delta,\Lambda$ by Lemma~\ref{test}.
Since $(1+k)T\le U$, comparison with \eqref{plow} bounds $U+D$ and
the weighted $|\ell_v|$ on bad and active vertices by $O(B)$.
The remaining good vertices have bounded $|\ell_v|$ and are
controlled by \eqref{bd}.
\end{proof}

\subsection{Restoration of the original scales}\label{unpad}
\begin{proof}[Proof of Proposition~\ref{finite}]
Take $t_*=2(\Delta+\Lambda)$, $H=t-\Delta$ and keep the cuts
$D'=\{i\in D:h_i>\Delta+\Lambda\}$. The largest-step rule makes
the caps precisely the cuts $h_i\ge t$ above the forest. Discarding
the bounded cuts changes no retained sublist. With masses as in
Theorem~\ref{forest}, subadditivity gives
\[
 B=\sum_{\rm leaves}m_v^\nu-H^\nu
 \le \Delta^\nu B(D)+\sum_{i\in D\setminus D'}h_i^\nu
 \lesssim B(D)
\]
since $B(D)\ge|D|+1$. As $H\asymp t$ and $b_i/H\ge h_i/t$ at
each cap, \eqref{master} bounds the first term in \eqref{finiteineq}.

Discarded cuts contribute $O(|D|)$ to the second term. At a
nonterminal interior vertex the original triple is
$(X-\Delta+1,Y-\Delta+1,b_i+\Delta-1)$. After normalization its
distance from $(X,Y,b_i)/m_i$ is $O(1/h_i)$. Using
$\ln u\le u-1$ and $b_i\le e_i<2b_i$ gives
\[
 e_i^\nu\Dkl(Q_i^D\Vert Q_*)\lesssim
 e_i^\nu\|Q_i^D-Q_*\|^2\lesssim b_i^\nu d_i^2+h_i^{\nu-2}.
\]
The sum is $O(B(D))$ by \eqref{master}. On the terminal path the
same estimate for the sum holds when $d_i\ge1/4$ by boundedness
of the divergence. Each remaining terminal separator satisfies
$H\le Y\le(\rho+1/4)b_i$ and $m_i\le(\rho^2+1/2)H$. They all lie
in the highest such block of mass $O(H)$, so there are only $O(1)$
of them and they cost $O(H^\nu)$.

For the last assertion take all cuts. Every vertex with $t_*<h_v<t$
is interior. There write $\delta'_v=m_v^\nu-X^\nu-Y^\nu$ for the
padded increment. One child receives the same added mass as its
parent. By concavity its $\nu$-power increases at least as much,
so $\delta'_v\le W_v^\nu-X_v^\nu-Y_v^\nu$. Telescoping over
all interior vertices, then using \eqref{scalar} and \eqref{master}, gives
\[
 \sum_v(-\delta'_v)_+\le B+T+\sum_v(\delta'_v)_+
 \le B+T+K^{-1}\sum_v\tau_v(\ell_v)_+\lesssim n .\qedhere
\]
\end{proof}

\section{Construction of the smooth convex objective}\label{turns}
Each nonterminal gap and its closing step must transfer a displacement
from one coordinate to the next. Call this a \emph{turn}. Its gain is
the usable output displacement divided by the input displacement.
The logarithms then add. We use an ordinary turn on a single gap
and a joint turn when we need the correction in \eqref{testineq}.
\subsection{The Moreau envelope}
For a maximum $F$ of affine functions, including zero, write
\[
 M_F(x)=\min_z\{F(z)+\tfrac12\sq{x-z}\}.
\]
All maxima below are over compact sets of affine functions.
If the plane with slope $g$ is active at $z$, the unique minimizer
at $x=z+g$ is $z$ by completing the square. In general minimizers
exist by coercivity and are unique by strict convexity.
At a minimizing $z$, $g=x-z$ supports $F$ there, as follows by
testing $z+\lambda(w-z)$, using convexity and sending $\lambda\downarrow0$.
Two such supports give
$\ip{g-g'}{z-z'}\ge0$, hence $\|g-g'\|\le\|x-x'\|$.
The support lower bound and testing the same $z$ at $x+v$ put
$M_F(x+v)-M_F(x)-\ip{g}{v}$ between zero and $\|v\|^2/2$.
Thus $M_F$ is convex and $1$-smooth, with gradient $g$.

Use $M_F/2$ in each group of turns so that two groups can share a
coordinate. Within a group the effective steps are $h_i/2$ on $M_F$.
Multiplying all points and slopes by $\sigma>0$ and all intercepts
by $\sigma^2$ preserves the trajectory and its gain.
A \emph{contact} means the point $z=x-g$ supporting the prescribed
gradient $g$ at the iterate $x$. All comparisons of planes are at $z$.

\subsection{The four-gradient construction}\label{joint}
An active stop has the following shape. Its two children and their
central separator give four smaller gaps and three interior cuts.
Work in half-step units. Write $s_0,\ldots,s_3$ for the sums in the
four gaps, $h_0,\ldots,h_2$ for the intervening steps and $h_3$ for
the closing step, all halved. Fix a constant $P>1$. The effective lengths
are
\[
 (a,b,c,d,e,f,g)=(s_0+1,h_0-1,s_1+1,h_1-1,s_2+1,h_2-1,s_3+1+P),
 \qquad W=h_3-1-P .
\]
Use local notation $U=a+b$, $J=e+f$, $L=U+c$, $R=J+g$, $T=L+d+R$.
Take $\Delta>2P+10$ and $\Lambda$ sufficiently large compared to
$\Delta/\delta$. Good splits at the three cuts imply
\[
 (a,b,c,d,e,f,g)/d=(1,1/\rho,1,1,1,1/\rho,1)+O(\delta).
\]
Indeed the two child masses divided by the central separator are
$\rho+O(\delta)$, while each child's mass divided by its own separator
is $\rho^2+O(\delta)$. Shifts of size $O(\Delta)$ fit in this tolerance.
Write
\begin{equation}\label{three}
 u=\frac{ac}{bL},\quad v=\frac{LR}{dT},\quad w=\frac{eg}{fR},
 \qquad (z_L,z_M,z_R)=-(\ln u,\ln v,\ln w).
\end{equation}
These are the inverse activities and log activities of the three splits.

\para{The local calculation}
We adapt the four gradients of \cite[Section~7.1]{JH}. The main
choice is which planes tie. Write $AB$ for an inner product and
$A^2=AA$. For gradients $A,B,C,D$ define
\begin{equation}\label{points}
 \begin{gathered}
 Z_3=PD,\quad Z_2=fC+gD,\quad Y=JC+gD,\quad Z_1=dB+Y,\\
 Z_0=bA+cB+Z_1,\qquad X=aA+Z_0 .
 \end{gathered}
\end{equation}
We want to start at $X$ and leave along $-D$, with $D^2=1$, $XD=0$.
At $Z_2$ the last two planes tie, at $Z_1$ all four, at $Z_0$ the
first two. These equations leave room to vary the gain.

\begin{lemma}[Local variation of the coefficients]\label{freedom}
For shapes near the one above and parameters
$(\theta,\xi,\chi)$ near $(1/\sqrt2,0,0)$ with $\chi\ge0$, the ties
can be realized in $\R^4$ with $N=\|X\|$ given by
\begin{equation}\label{norm}
 \frac{N^2}{vT^2}
 =1+\theta(uvw-1)+\xi(uv-1)+\chi(u-1).
\end{equation}
\end{lemma}
\begin{proof}
Put $j=1-\theta-\xi$ and $\sigma_0=jLR/(L+d)$.
Choose $D,C$ with
\[
 D^2=1,\qquad CD=1-\theta R/J,\qquad C^2=CD+g(1-CD)/f .
\]
The last equation gives $(C-D)Z_2=0$. Choose $X$ of length $N$
with $XD=0$, $XC=\chi RT/J$. Finally choose $Z_1$ by
\[
 Z_1C=Z_1D=\sigma_0,\qquad XZ_1=T\sigma_0,\qquad
 Z_1^2=(d+R)\sigma_0.
\]
These choices are feasible by orthogonal projection. At the central
shape in units $d=1$ and the central parameters, $C,D$ are independent,
$X$ is orthogonal to them, $N=T$ and $\sigma_0=1/2$.
The vector $E=Z_2/(f+g)$ satisfies $EC=ED=E^2>1/2$.
The shortest vector with the three required projections has squared norm
$\sigma_0^2/E^2+T^2\sigma_0^2/N^2< (d+R)\sigma_0$.
All inequalities are strict and persist nearby. Use a fresh orthogonal
direction for the remaining length.

Recover $B=(Z_1-Y)/d$ and $A=(X-Z_1-cB)/U$. Then
$BZ_1=AZ_1=\sigma_0$. The tie $(A-B)Z_0=0$ is equivalent to
$X(A-B)=(ac/b)(B^2-AB)$ by $X=Z_0+aA$.
To check it, substitute
\[
 \begin{aligned}
 XY&=\chi RT,& d\,XB&=T\sigma_0-XY,\\
 Y^2&=R^2(1+\theta(w-1)),&d^2B^2&=Y^2+(d-R)\sigma_0 .
 \end{aligned}
\]
Indeed $U(B^2-AB)=LB^2+\sigma_0-XB$, so the required identity becomes
$N^2=(L+d)XB+XY+Lu(LB^2+\sigma_0-XB)$. Dividing by $vT^2$
gives $j+\xi uv+\theta uvw+\chi(u-1)$, exactly \eqref{norm}.
\end{proof}

\para{The linearized coefficients}
The logarithmic gain is $\ln(W/N)$. Its linearization in the three log activities
at zero, after subtracting $\ln(W/T)$, is
\begin{equation}\label{response}
 \tfrac12\big[(1+\theta+\xi)z_M+(\theta+\xi+\chi)z_L+\theta z_R\big].
\end{equation}
At the central parameters this is the average of $0,z_M,z_M+z_L+z_R$
with weights $((1-1/\sqrt2)/2,1/2,1/(2\sqrt2))$. These are the
fractions of cells under $Q_*$ that end a domino, carry a zero,
or form a single one, respectively, by division by the mean tile length.
The central coefficients are perturbed in the actual construction
to allow independent variations in all three directions.
Fix a small $\zeta>0$ and center the parameters at
$(1/\sqrt2,-\zeta,\zeta)$. The coefficients in \eqref{response}
are then $(\lambda,\mu,\mu)$ in middle, left, right order, where
\[
 \mu=\frac{1}{2\sqrt2},\qquad \lambda=\tfrac12+\mu-\zeta/2.
\]
The affine map of the three parameters to the three coefficients
is invertible. A small closed cube about these coefficients is feasible
with $\chi>0$. Choosing its best vertex gains the half-width times
$|z_M|+|z_L|+|z_R|$ over the central linear form. This absorbs the
uniform quadratic Taylor remainder in \eqref{norm} for small $\delta$.
In particular, for all $(l,q)$ in a sufficiently small neighborhood
of $(\lambda,\mu)$ we can attain at least
\[
 \ln(W/T)+l z_M+q(z_L+z_R).
\]
This expression is a convex combination with weights $(1-l,l-q,q)$
of the logarithms of
\begin{equation}\label{threeprod}
 W/T,\qquad Wd/(LR),\qquad Wbdf/(aceg).
\end{equation}
Twice every effective gap mass at these resolutions is at most its
mass with padding $\Delta$, and twice every effective separator or
closing weight is at least its padded counterpart. Thus each product
dominates the actual product of closing weights divided by masses.
Use $l=l_v+\gamma\,\mathrm{sign}(\ell_v)$ and $q=q_v$, choosing
$\gamma$ small enough to stay in the neighborhood. This proves exactly
the joint contribution in \eqref{testineq}, including its absolute value.

\para{The trajectory}
Let $(G_0,G_1,G_2,G_3)=(A,B,C,D)$ and
$F(z)=\max\{0,\max_i G_i z-P\}$.
The plane of $G_i$ is active at $Z_i$. We check the strict inequalities
at the central shape and parameters.
The four inner products at $Z_0$ in units of $d$ are
$(2\rho,2\rho,-3/2-\sqrt2/4,1/(2\rho))$.
At $Z_1$ all four tie at $d/2$. At $Z_2$ the last two tie above the
first two since the projections on $D$ agree for $A,B,C$ and
$C^2>CA,CB$. Substitution gives all off-diagonal products negative
except $AC=3/2+\sqrt2/4<C^2=2+\sqrt2/2<A^2$.
These strict inequalities persist for our choices. The active value at
the first three contacts is $\gtrsim d$ since $d\gg P$, and at $Z_3$
the last plane ties zero. Since $G_i^2>G_iG_j$ for $j\ne i$, the
same plane works at $Z_i+tG_i$ for $t\ge0$.
Each gap runs from $Z_i+(1+s_i)G_i$ to $Z_i+G_i$.
The next half-step lands at the start of the next gap by
\eqref{points}, and the closing one ends at $-WD$.

We record the bounds for joining turns. For any prescribed contact
$z=Z_i+tG_i$, $0\le t\le s_i$, and $V=-D$,
\begin{equation}\label{port}
 XG_i\ge0,\qquad 0\le Xz\le 1.05\,T F(z),\qquad
 Vz\le0,\qquad VG_i\le .22 .
\end{equation}
Indeed $XA,XB>0$ at the center, $XC\ge0$, $XD=0$ and $z$ is a
nonnegative combination of the gradients. As $X/T$ is a convex
combination of $A,B,C,D$ with weights $(U,c+d,J,g)/T$, for $i<3$ use
$Xz\le T(F(z)+P)$ and $F(z)\gtrsim d$, and for $i=3$ use $Xz=0$.
The last bound follows from $g/(T-g)=1/(2\rho)$ at the center.
For the sign of $Dz$, test the far ends of the first three segments.
We have $D(Z_0+aA)=0$, $D(Z_1+cB)>0$ by continuity, and
$D(Z_2+eC)=R(1-\theta)>0$. All input and output directions are unit
vectors after dividing $X$ by $N$.

\subsection{A single turn along a circular arc}\label{ordinary}
Here we only need a fixed accuracy $\epsilon$. We give a planar
construction, following the reverse-trajectory idea of \cite{YL,Bell}.
Take $0<\eta<1/10$ with $\ln(1+2\eta)<\epsilon$.
Set $p_0=(\eta,-\eta)$, $R_0=1+\eta$ and
\[
 n_\theta=(\sin\theta,\cos\theta),\quad
 v_\theta=p_0+R_0 n_\theta,\quad
 0\le\theta\le\Theta=\arccos(\eta/R_0),\quad
 K_0=\conv(\{0\}\cup\{v_\theta\}).
\]
The arc goes from $(\eta,1)$ to $(C_0,0)$ with $1<C_0<1+2\eta$.
The vector $n_\theta$ supports $K_0$ at $v_\theta$ by the circle
equation. Each $(u,y)\in K_0$ has $0\le\eta y\le u\le C_0$ and
$(u,0)\in K_0$.

\para{Backward recursion}
Start at $r=(\eta,5)=v_0+4n_0$. For each half-step $\beta$ in reverse
order choose $v=v_\theta$ so that $r'=r+\beta v$ has $r'-v$ supporting
$K_0$ at $v$. To do this, put $a_0=r+(\beta-1)p_0$.
Its first coordinate is nonnegative and its coordinate sum is at least
five. If its direction is on the arc of normals, choose that normal.
Then $r'-v=a_0+(\beta-1)R_0 n_\theta=\lambda_0 n_\theta$ with
$\lambda_0\ge4$ by the second coordinate. If its direction has passed
$n_\Theta$ towards the horizontal, choose $v_\Theta$. Then $r'-v$
is still past $n_\Theta$ and has second coordinate $r_2\ge5$, so lies
in the cone spanned by $n_\Theta$ and the positive horizontal axis.
For the next half-step $\beta'$ the tangential component of
$r'+(\beta'-1)p_0$ equals that of $a_0$ plus
$\beta'\ip{v_\Theta}{n'_\Theta}\ge0$. Thus the corner remains valid.

Before the horizontal choice each step turns $r$ towards the horizontal.
Indeed the component of $v_\theta$ along $n'_\theta$ is at least $\eta$.
Since $r'=v+\lambda_0 n_\theta$ and $\|v\|\le2$,
\[
 \sin\angle(r,r')\ge\frac{\beta\lambda_0\eta}{\|r\|\|r'\|}
 \ge\frac{\eta}{3}\ln\frac{\|r'\|}{\|r\|}.
\]
The angles sum to at most $\pi/2$. Thus the last reverse point
$(u_0,y_0)$ satisfies $y_0\le6e^{5/\eta}$, even for a gap of arbitrary
length. Write $D_0=y_0/\eta\le D_*=6e^{5/\eta}/\eta$.

\para{Forward recursion}
Reflect by $J_0=\diag(1,-1)$ and put $z_c=(D_0,y_0)$,
$F(z)=\max_{v\in K_0}\ip{J_0v}{z-z_c}$.
The support conditions give exactly the iterates $z_c+J_0r$ in reverse
order. They start at $(U,0)=(D_0+u_0,0)$ and end the gap at
$z_c+J_0(\eta,5)$. Input remains nonnegative and output stays in
$[0,y_0)$ until the closing step $h$, which takes the output to
$y_0+h/2-5$. Take $P\ge D_*^2$ and $\Delta>2P+10+2D_*$.
For the nonterminal mass $m$ and weight $w=h-\Delta$,
\[
 U\le D_*+\eta+(1+2\eta)(m-\Delta)/2\le(1+2\eta)m/2,\qquad
 h/2-5\ge w/2 .
\]
So the logarithm of excess output divided by input is at least
$\ln(w/m)-\epsilon$.

At every contact $z$, $F(z)\ge1$ and $0\le z_1\le F(z)+D_0$.
Use $\lambda_0\ip{v_\theta}{n_\theta}\ge4(1-\eta)$ on the arc,
and the supporting cone at the corner, where the second coordinate
before reflection is at least five. The upper bound uses $(1,0)\in K_0$.
The function vanishes at nonpositive input and nonnegative output by
$u\ge\eta y$. For output at least $y_0$ it is independent of the output
since $(u,0)$ can replace $(u,y)$.

\subsection{Compatibility of consecutive turns}\label{glue}
We now finish Lemma~\ref{test}. Use the joint construction at the
selected stops and the ordinary construction at all other nonterminal
stops. The last actual closing step is a cap or lies on the terminal
path, so the last turn is ordinary. End a group at each ordinary turn.
Each group starts with zero or more joint turns.

\para{Within a group}
Identify each output axis with the next input axis, using fresh
orthogonal directions otherwise. Scale the next turn to start at the
preceding endpoint. Take the maximum of all the planes of this group
and zero. Nonadjacent turns have disjoint coordinates and nonpositive
intercepts. Later planes cannot dominate at earlier contacts by the
output sign in \eqref{port} and the nonnegative input slopes.

For the other direction, let $v_0$ be the scale of a joint turn with
actual closing step $h$. Its planes on the shared axis are bounded
above by $.22v_0 x-v_0^2P$ at a nonnegative coordinate $x$.
The next input equals $v_0 W_0$ with $W_0=h/2-1-P$.
The next gap is contained in the right child of the good closing cut,
so its mass $m$ is at most $(\rho+\delta)h$.
Let $\sigma$ be the scale of this next turn and $q$ its active value
at a contact with shared coordinate $x$.

If it is joint, $\sigma N=v_0W_0$, $T\le m/2$, and
\eqref{port} gives $v_0x\le1.05\,Tq/W_0\le3q$.
If ordinary, $\sigma U=v_0W_0$ implies $v_0/\sigma\le3$ for small
$\eta,\delta$ and large $\Lambda$. The contact bounds give
$q\ge\sigma^2$ and $x\le q/\sigma+\sigma D_*$. Therefore
\[
 .22v_0x-v_0^2P\le .66q+.22v_0\sigma D_*-v_0^2P
 \le .66q+.013\sigma^2\le q .
\]
Thus the prescribed planes remain active. All choices are uniform
once $\eta$ is fixed, then $P,\Delta$ and finally $\Lambda$.

\para{Between groups}
A group envelope vanishes at nonpositive input with all other
coordinates zero. Its output derivative is zero whenever the output
is at least the scaled level of the ordinary turn, for any values of
the other coordinates. Indeed, at fixed other coordinates the maximum
of the planes is minimized at every such output. The minimizer in the
envelope therefore keeps that coordinate fixed. During a group the
input stays nonnegative up to its last step. For a joint turn this
follows from the nonnegative input slopes and the orthogonal endpoint.

Start the first group at unit input. Use the output minus the release
level as the next group's input, scaling the next group to the excess
attained. All private coordinates start at zero. Sum the envelopes
with coefficient $1/2$. Until handover the next group is at rest.
Afterwards the preceding group has zero derivative on the shared
axis for as long as the next group needs it, even if the old private coordinates move. This proves the prescribed
evolution by induction. The origin minimizes every term and the initial
distance is one. The sum is $1$-smooth since each coordinate occurs
at most twice. Indeed apply $(a+b)^2/4\le(a^2+b^2)/2$ to the changes
in each gradient coordinate and then the Lipschitz bounds of the groups.

\para{The terminal gap}
Let $D$ be the product of the realized gains and $s$ the remaining
step sum. On the last excess coordinate add half the function with
value zero at zero and derivative $\min\{D/(1+s),\max\{0,x\}\}$.
This uses the coordinate at most twice in total. The tail starts at $D$,
stays on the constant slope and ends at $D-sD/(2(1+s))$.
The last term alone gives, for $r=\E_n(h)$,
\[
 r\ge\frac{D^2}{2(1+s)},\qquad
 D\frac{H}{H+s+\Delta}\le\frac{\sqrt{H(1+s)}}{H+s}\le1
\]
by $2rH\le1$ and $H\ge1$. An empty product uses the initial unit
coordinate. Taking logarithms includes the terminal score and proves
\eqref{testineq}. \hfill$\square$

\end{document}